\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Competing Quotient Dimensions in Private Zero Testing},pdfauthor={Junho Yeo},pdfsubject={Weighted linear codes and finite projective planes}}

\newtheorem{theorem}{Theorem}
\newtheorem{addition}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\F}{\mathbb F}

\newcommand{\PG}{\mathrm{PG}}

\newcommand{\codim}{\operatorname{codim}}

\begin{document}

\title[Competing quotient dimensions]{Competing Quotient Dimensions\\ in Private Zero Testing}
\author{Junho Yeo}
\address{Independent Researcher}
\email{\href{mailto:i@junho.io}{i@junho.io}}
\urladdr{\url{https://orcid.org/0009-0005-7827-6941}}
\date{24 December 2026, version 1.0}

\begin{abstract}
For a prime $p$, we test whether a vector in $\F_p^d$ is zero by sampling a linear quotient. The budget $K$ charges the size of the quotient once for each distinct kernel of positive mass. For $K\ge pd$, the optimal worst-case detection probability $\Delta$ is the largest minimum weighted support of a nonzero word among affordable linear codes of dimension $d$ with probability weights. The block dimensions may vary. For fixed excess $b=\lfloor K/p\rfloor-d\ge0$ relative to the threshold $pd$, we express $1/\Delta$ as the minimum of finitely many rational affine candidates in $d$. Each candidate is defined on a singleton or an integer ray, possibly restricted to one parity when $p=2$. We construct the candidates in parity-check spaces of dimension at most $b$ and determine the eventual slopes. In the binary case we evaluate the first ten widths starting at $K=2d$ and show that for $b=4$ and $d\ge9$ all detection-optimal laws give the same multiset of probabilities on their distinct positive-mass kernels. For odd primes we obtain exact values in a range where $b$ may grow with $d$. In dimension three, translated parabolas show that for every prime $p\ge23$ all detection-optimal laws use both ranks one and two whenever $p(p-1)/2\le\lfloor K/p\rfloor<p^2$. For $p=5$ the first compulsory mixture occurs at $K=55$, but a single rank suffices again at $K=65$. We determine all such transitions for $p=5$.
\end{abstract}
\maketitle

\section{The private game and its code representation}
Over $\F_2^9$, a budget of 26 states forces every detection-optimal law to use exactly seven distinct kernels: one of codimension one and six of codimension two. Four have probability $2/17$ each and three have probability $3/17$ each (Theorem~\ref{thm:law}).

Fix a prime $p$ and integers $d,K\ge1$. A player privately samples a linear quotient of $V=\F_p^d$. From the quotient and the image of the input vector $x$, the player must decide whether $x=0$. We seek the largest probability of a correct decision that the player can guarantee for every $x$.

Let $H_i\le V$ be the distinct kernels in the support of the law, $a_i=\codim H_i$ their quotient ranks and $\lambda_i$ their probabilities. Each kernel costs the size of its quotient, regardless of its probability. Thus $\sum_i\lambda_i=1$ and the state budget requires $\sum_i p^{a_i}\le K$. Write
\[
 \rho_*=\min_{\text{affordable mixtures}}\max_{x\ne0}\sum_{i:x\in H_i}\lambda_i,
 \qquad \Delta=1-\rho_*,\qquad U_K=\frac1{1+\rho_*}.
\]
Here $\rho_*$ is the least possible worst-case collision probability, $\Delta$ is the greatest guaranteed probability of detecting a nonzero vector, and $U_K$ is the optimal worst-case decision success. To see the last assertion, always reject a nonzero image. Let $z$ be the probability of accepting the zero input. If $z>0$, condition the law of the test on acceptance at zero. The conditional law is affordable, so some nonzero vector lies in the sampled kernel with conditional probability at least $\rho_*$. The player therefore accepts that vector with probability at least $z\rho_*$. The guaranteed success is at most $\min\{z,1-z\rho_*\}$, also when $z=0$. A minimizing law attains the maximum of this bound by accepting a zero image with probability $1/(1+\rho_*)$ in every test.

\subsection{A weighted support criterion}
In the coding formulation of equality testing, minimum distance controls the probability of detection~\cite{Stinson,Jacobs}. Here we vary both the block dimensions and the probabilities. The state cost of a block grows exponentially with its dimension.

For $\Delta>0$ put $T=1/\Delta$, so $U_K=T/(2T-1)$. We may transfer any mass on the trivial quotient to a nontrivial one without decreasing detection. A family with positive detection gives an injective joint map from $V$ to the product of its quotients. Its image is a code
\[
 C\le\bigoplus_i\F_p^{a_i},\qquad \dim C=d,\qquad h=\sum_i a_i-d.
\]
Conversely, identify $V$ linearly with such a code and take the coordinate projections as tests. A projection may have rank less than its nominal dimension $a_i$. We may restrict each projection to its image and merge equal kernels without changing detection on any input. The actual cost is at most $\sum_i p^{a_i}$.

Write $C=\ker A$ for a surjection $A$ onto $\F_p^h$, and let $E_i$ be the image of the $i$th block under $A$. For nonnegative block weights $y_i$, impose
\begin{equation}\label{eq:support}
  \sum_{i\in S} y_i\ge1
  \quad\text{whenever}\quad
  \sum_{i\in S}a_i>\dim\!\left(\sum_{i\in S}E_i\right).
\end{equation}
The rank inequality holds precisely when some nonzero codeword has support contained in $S$. Thus~\eqref{eq:support} is equivalent to requiring weighted support at least one for each nonzero word. In particular, deleting blocks of total dimension greater than $h$ leaves fewer than $d$ coordinates, so the deleted blocks have total weight at least one. We call this the deletion rule.

The minimum of $\sum_i y_i$ over affordable codes and weights satisfying~\eqref{eq:support} equals $T$. Indeed, dividing the probabilities of a family by its guaranteed detection probability, when positive, gives feasible weights. Conversely, discard zero projections, which contribute to no weighted support. The remaining weights sum to at least one since $d\ge1$. Normalizing them to sum to one gives detection at least the reciprocal of their original sum.

\subsection{Relation to private computation and earlier work}
Consider a width-$K$ private-coin reader testing whether a sum of vectors
in $V$ is zero. It reads each whole vector once in a prescribed order.
The transitions may depend on the position and length, but only the
state persists between letters.
For fixed $p,d,K$, the optimal worst-word success tends to $U_K$ as the
length tends to infinity, by the quotient characterization and collision
reduction in~\cite[Theorem~A, Corollary~1 and Proposition~5]{main}.
This is a limiting interpretation. Our optimization is finite, and its
proofs require no statement about readers or convergence rates.

For nontrivial finite abelian groups, the threshold for positive advantage
and the private value at this threshold are given in~\cite[Theorem~6]{main}. The private curve
of~\cite[Theorem~7]{main} includes the rank-one regime $K<p^2$ over
$\F_p^d$. We derive the threshold here directly to express the remaining
budget as an excess. Our question is which dimensions and weights can
attain the optimum once other ranks are affordable. The complete binary
table in Theorem~\ref{bin:table} and the criterion in
Corollary~\ref{bin:mix} include, in particular, the two widths $2d+4$ and
$2d+5$ for $d\ge4$ from an earlier draft of the state-budget project.
The full binary table is presented here.

We study how the optimum varies with $d$ at fixed excess and which ranks and probabilities attain it. Section~\ref{env:section} gives a finite formula. Sections~\ref{bin:section} and~\ref{odd:section} evaluate it in the binary and odd-prime ranges below. Section~\ref{plane:section} fixes $d=3$ and varies the budget.
Theorem~\ref{thm:terminal} gives a terminal interval of compulsory
mixing. Such an interval need not start at the first mixed-only
budget: over $\F_5^3$ mixing is forced, then optional, then forced
again (Theorem~\ref{thm:five}).

\paragraph{Codes and matroids.}
Additive coding theory treats mixed alphabets, including binary singletons and pairs~\cite{BEFMP,BMP}. The deletion argument has precedents in Singleton bounds for unequal alphabets and weighted Hamming metrics~\cite{YKPZ,BRW,BRW2}. Kurz~\cite[Section~4.3, Theorem~4.25 and the following example]{Kurz26} studies projective systems of mixed dimensions and gives lengths at which divisibility forces mixing. In our problem the budget constrains the support of the law, while its probabilities may be arbitrary nonnegative reals summing to one.

For a fixed rank-one system, consider the column matroid of a parity-check matrix. Each dependent set contains a circuit, so the minimum weighted support in~\eqref{eq:support} equals the minimum circuit weight. Maximizing this minimum over probability weights gives the systole of the matroid in the terminology of~\cite{DIK}. The column matroid of a generator matrix gives the dual description by cocircuits; see also~\cite{CO} for cogirth bounds. We allow block maps of different dimensions. A higher-dimensional block incurs one charge, and its weight counts only once when its projection is nonzero.

\section{A finite formula at fixed excess}\label{env:section}

A block of rank $a\ge1$ costs $p^a=p(a+e_a)$ states, where
$e_a=p^{a-1}-a$. This surcharge starts at zero, has successive differences
$(p-1)p^{a-1}-1\ge0$, and tends to infinity. It vanishes only at rank one
and, for $p=2$, also at rank two.
Positive detection requires an injective joint map, hence total rank at
least $d$. Thus $U_K=1/2$ below $pd$, while at $pd$ the $d$ coordinate
projections already give positive detection.

For $K\ge pd$, put $b=\lfloor K/p\rfloor-d$. Consider a family with
positive detection, with trivial quotients removed and equal kernels
merged. Its budget condition is
\begin{equation}\label{env:budget}
  h+\sum_i e_{a_i}\le b,\qquad h=\sum_i a_i-d\ge0.
\end{equation}
Write $T_{p,b}(d)$ for $T=1/\Delta$ at this budget. The remainder of $K$
modulo $p$ does not matter, and $U_K=T_{p,b}(d)/(2T_{p,b}(d)-1)$.

\begin{theorem}[Finite lower envelope]\label{env:finite}
For each $p$ and $b\ge0$, one can construct a finite list of rational
affine functions of $d$, each defined on a singleton or on an integer
ray $d\ge d_0$, possibly restricted to one parity. For every $d\ge1$,
$T_{p,b}(d)$ is the minimum of the entries defined at $d$. For odd $p$
no parity restrictions are needed.
\end{theorem}

We enumerate subspaces in the parity-check spaces $\F_p^h$ with $h\le b$
rather than kernels in $\F_p^d$. The bound $b$ applies to the check
dimension; both the nominal block ranks and the number of variables in
the polytopes below may exceed it. The list can grow rapidly with $b$.

\paragraph{Types and base counts.}
For each integer $0\le h\le b$, list the types
\[
 j=(r_j,E_j),\qquad r_j\ge1,\quad e_{r_j}\le b-h,\quad
 E_j\le\F_p^h,\quad \dim E_j\le r_j.
\]
Here $r_j$ is a positive integer, the nominal rank, and $E_j$ is its block image
under the parity check. Include the zero subspace. Choose integer base
counts $n_j$ as follows:
\[
  0\le n_j\le
  \begin{cases}
    \lfloor(b-h)/e_{r_j}\rfloor & e_{r_j}>0,\\
    2 & e_{r_j}=0.
  \end{cases}
\]
Keep the pattern if $J=\{j:n_j>0\}$ is nonempty and
\[
  \sum_{j\in J} n_j e_{r_j}\le b-h,\qquad
  \sum_{j\in J} E_j=\F_p^h.
\]
Call a type repeatable if $e_{r_j}=0$ and $n_j=2$. The actual counts
are $m_j=n_j+q_j$, where the $q_j$ are nonnegative integers and vanish
outside the repeatable types. Thus only the distinction between zero,
one and at least two occurrences is recorded for a type of zero surcharge.

\paragraph{Weights.}
For each retained pattern form the following polytope in $|J|$ variables.
The variable $z_j$ is the normalized weight $y_i$ of each block of type $j$.
\begin{equation}\label{env:polytope}
\begin{aligned}
  0\le z_j\le1 &\quad (j\in J),\\
  2z_j\ge1 &\quad (j\in J,\ n_j\ge2),\\
  \sum_{j\in S}z_j\ge1 &\quad
    \left(S\subseteq J,\quad \dim\sum_{j\in S}E_j<\sum_{j\in S}r_j\right).
\end{aligned}
\end{equation}
In the last line it suffices to use inclusion-minimal deficient sets $S$,
by nonnegativity. Each has at most $h+1$ members: removing any member
leaves total rank at most $h$. Enumerate the vertices by taking every
choice of $|J|$ inequalities with linearly independent normals, solving
its square system of equalities and retaining the feasible solutions.

\paragraph{Entries in the list.}
At each vertex put
\[
  L=\sum_{j\in J}n_jz_j,\qquad R=d+h-\sum_{j\in J}n_jr_j.
\]
Let $u$ and $v$ be the least $z_j$ among repeatable types of rank one
and rank two, respectively, whenever such types exist. Include each row
for which the required minima exist, on the indicated domain of positive
integers $d$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Value & Required minima & Condition on $R$\\
\midrule
$L$ & none & $R=0$\\
$L+Ru$ & $u$ & $R\ge1$\\
$L+Rv/2$ & $v$ & $R\ge2$ even\\
$L+(R-1)v/2+u$ & $u,v$ & $R\ge1$ odd\\
\bottomrule
\end{tabular}
\end{center}
There is no entry for $R<0$. Discard empty domains. All coefficients and
domains are determined by $p,b$ alone, since $R$ is $d$ plus a fixed
integer.

\begin{proof}[Proof of Theorem~\ref{env:finite}]
Take any affordable family with positive detection and its parity-check
representation. By \eqref{env:budget} its types occur in the list. For
positive surcharges record all occurrences; otherwise cap the count at
two. The images span because the check has rank $h$.

Permuting blocks within a type preserves every rank comparison in
\eqref{eq:support}. Averaging over these permutations preserves feasibility
and the sum of weights. Truncating each weight at one cannot spoil a
constraint, since all other weights are nonnegative. Two blocks of the
same type already form a deficient pair, as $2r_j>\dim E_j$. Thus
$2z_j\ge1$ accounts for every constraint containing a repetition. The
remaining constraints use distinct types, exactly as in
\eqref{env:polytope}. In particular, the feasible polytope after averaging
and truncation is the same for every completion of the base counts.

The polytope is bounded and contains the all-ones vector. For any actual
counts the cost $\sum_jm_jz_j$ therefore has a vertex minimizer. At a
vertex the tight normals span the variable space, since otherwise a small
perturbation along a nonzero vector orthogonal to all of them would be
feasible in both directions.
The square systems above thus give all vertices, with rational coordinates.
For fixed $d$ the rank equation $\sum_jm_jr_j=d+h$ leaves only finitely
many completions, so we can minimize over vertices first and then over
completions at each vertex.

The missing rank is $R$. Extra blocks of a given rank can all be put in
the cheapest repeatable type of that rank. If both ranks are available
and $R\ge0$, using $k$ extra rank-two blocks costs, beyond $L$,
\[
   (R-2k)u+kv=Ru+k(v-2u),\qquad 0\le k\le\lfloor R/2\rfloor.
\]
An endpoint is optimal. If only rank two is available, $R$ must be even;
if neither rank is available, $R$ must vanish. This gives precisely the
entries in the table. The minimum of the list is therefore no larger than
$T_{p,b}(d)$.

Conversely, take any defined entry and use the counts realizing its cost.
For each block of type $j$ choose a linear surjection $\F_p^{r_j}\to E_j$.
Summing the maps in $\F_p^h$ gives a check of rank $h$ by the spanning
condition. Its kernel has dimension $d$, so identify it with $\F_p^d$.
The nominal state cost is
\[
  \sum_j m_j p^{r_j}
  =p\left(d+h+\sum_j n_j e_{r_j}\right)\le K.
\]
Every nonzero word has weighted support at least one by
\eqref{env:polytope} and \eqref{eq:support}. A coordinate projection of
the kernel need not have its nominal rank. Restricting its codomain to
its actual image preserves the zero test and can only lower the price.
Discard zero projections and zero weights, and merge equal kernels by
adding weights. Every weighted support is unchanged, so the remaining
sum is still at least one since $d\ge1$. Normalizing now gives detection
at least the reciprocal of the listed cost. This proves the opposite
inequality without any additional projection-rank conditions.

Finally, there are finitely many types because $e_a$ tends to infinity.
All enumeration before the table is finite and independent of $d$. For
odd $p$ only rank one is repeatable, so the last two rows never occur.
\end{proof}

\begin{theorem}[Eventual dependence on dimension]\label{env:affine}
Fix $p$ and $b\ge0$. There are computable rational numbers $\beta_0,\beta_1$
and a computable integer $d_0$ such that, for all $d\ge d_0$,
\[
 T_{p,b}(d)=\alpha d+\beta_{d\bmod 2},\qquad
 \alpha=
 \begin{cases}
   1 & p>2,\ b=0,\\
   1/4 & p=2,\ b\ge2,\\
   1/2 & \text{otherwise}.
 \end{cases}
\]
For odd $p$ one has $\beta_0=\beta_1$.
\end{theorem}

\begin{proof}
Every entry on an unbounded domain has slope $u$ or $v/2$. Each repeatable
type has weight at least $1/2$ by the pair constraint, and weight one if
$r_j>h$ by the singleton constraint. For odd $p$ this gives slope at
least $1/2$, or at least one when $b=0$. For $p=2$, it gives at least
$1/4$, improved to $1/2$ when $b\le1$ because then $2>h$.

The following constructions attain these slopes on both parities.
For odd $p$ and $b=0$, use $d$ independent singleton coordinates of unit
weight. For odd $p$
and $b\ge1$, impose one sum check on $d+1$ singleton coordinates. No
nonzero word has singleton support, so weights $1/2$ give cost $(d+1)/2$.
For $p=2$ and $b\le1$, partition the coordinates into pairs and at most
one singleton, giving cost $\lceil d/2\rceil$ with unit weights.
Finally, for $p=2$, $b\ge2$ and $d\ge4$, partition $d+2$ coordinates in
the same way. Map each pair identically to $\F_2^2$ and the possible
singleton injectively into this plane. The sum of the maps has rank two,
and each block map is injective. Its kernel has dimension $d$ and no
nonzero word supported on a single block. Weights $1/2$ give cost
$\lceil(d+2)/2\rceil/2$. All four constructions satisfy
\eqref{env:budget}.

For each parity, take $d$ beyond all singleton domains and all starting
points of rays in Theorem~\ref{env:finite}. Among the remaining lines,
choose one of least slope and, subject to this, least intercept. It
attains the minimum beyond all its crossings with lines of greater
slope. The matching bounds force its slope to be $\alpha$. Taking $d_0$
beyond all these cutoffs suffices for both parities. For odd $p$ the
same lines are available on both parities.
\end{proof}

The eventual affine formula is for $T$, with decision success given by
$U_K=T/(2T-1)$. In the program interpretation, the limit in input length
is taken separately for each dimension.

\section{The first ten binary widths}\label{bin:section}

Over $\F_2$, one rank-two test costs as much as two rank-one tests.
We use this equality to group rank-one tests in pairs when proving
lower bounds on $T$. At $b=4$ a four-dimensional check space can
accommodate five binary planes meeting pairwise only at zero.

\begin{theorem}\label{bin:table}
Let $p=2$, $d=2t+\epsilon$ with $\epsilon\in\{0,1\}$, and
$b=\lfloor K/2\rfloor-d$. For $d\ge7$ the following table gives
$T=1/\Delta$, and hence $U_K=T/(2T-1)$, at both widths in each column.
\[
\begin{array}{c|ccccc}
 b&0&1&2&3&4\\ \hline
 T &t+\epsilon&t&\dfrac{t+1+\epsilon}{2}&\dfrac{t+1+\epsilon}{2}
   &\dfrac{t+2+\epsilon}{2}-\dfrac23
\end{array}
\]
For smaller dimensions the values of $T$ are
\begin{center}
\begin{tabular}{@{}c*{5}{c}@{}}
\toprule
$d\backslash b$ & $0$ & $1$ & $2$ & $3$ & $4$ \\
\midrule
$1,2$ & $1$ & $1$ & $1$ & $1$ & $1$ \\
$3$   & $2$ & $1$ & $1$ & $1$ & $1$ \\
$4$   & $2$ & $2$ & $3/2$ & $3/2$ & $1$ \\
$5$   & $3$ & $2$ & $2$ & $2$ & $5/3$ \\
$6$   & $3$ & $3$ & $2$ & $2$ & $5/3$ \\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
Discard tests of zero weight and trivial quotients. Neither contributes
to any weighted support, and a trivial quotient of positive weight would
preclude optimality. The remaining joint map is injective, since every
nonzero input must have weighted support at least one. Measure cost in units
of two states. The cost is integral in these units, so we may pad to
exactly $d+b$ units by appending zero coordinates of weight zero, each
in a nominal one-dimensional block. Combine arbitrary pairs of
singletons, adding their weights. This preserves the cost in nominal
dimensions and the total weight, and cannot decrease the weighted
support of any word. At most one singleton remains.

Throughout the converse, take a parity-check map on the full ambient
product of the nominal blocks, even when some coordinates are redundant.
The code still has dimension $d$, so~\eqref{eq:support} applies to this
product without a surjectivity assumption on the coordinate projections.
In particular, a dummy block may be deleted along with other blocks
in the deletion rule, but contributes no weight. Every choice of pairing
gives a valid lower bound on the original total weight.

Write $m$ for the number of blocks. The check dimension $h$ satisfies
\[
 h+\sum_{i=1}^m e_{a_i}=b,\qquad
 e_1=e_2=0,\quad e_3=1,\quad e_4=4,\quad e_a>4\quad(a\ge5).
\]
Call blocks of dimensions two and three pairs and triples, respectively.
Unless a rank-four block occurs, let $z,\ell,s$ be the numbers of
triples, pairs and singletons. Then
\begin{equation}\label{bin:counts}
 h=b-z,\qquad s=(\epsilon+b)\bmod 2,\qquad
 \ell=t+\left\lfloor\frac{\epsilon+b}{2}\right\rfloor-2z,
 \qquad m=z+\ell+s.
\end{equation}
We repeatedly use the deletion rule: blocks of total dimension greater
than $h$ have combined weight at least one. If every two of $u\ge2$
blocks meet this condition, their total weight is at least $u/2$ by
summing over the pairs of blocks.

\paragraph{Excess zero and one.}
For $b=0$ we have $h=0$ and $m=t+\epsilon$. Every block weighs at
least one. Use the direct sum of $t$ pairs and $\epsilon$ singletons
with unit weights. This gives the same answer even for $d=1,2$.
For $b=1$, $d\ge2$ and $z=0$, every pair alone has dimension above $h=1$,
and there are $t+\epsilon$ such pairs. For $z=1$ all $m=t$ blocks
qualify individually. Thus $T\ge t$. For even $d$ the previous
construction suffices; for odd $d\ge3$ take one triple and $t-1$
pairs in direct sum, with unit weights.

Whenever $K\ge 2^d$ the identity test gives $T=1$, the smallest
possible value. This settles the remaining entries for $d\le3$, as
well as $d=4$, $b=4$.

\paragraph{Excess two and three, $d\ge4$.}
At $b=2$ take $t+1$ pairs and $\epsilon$ singletons. Map each pair
isomorphically to $\F_2^2$ and the singleton, if present, injectively
into it. Use the kernel of the sum of the maps. The check is onto,
the kernel has dimension $d$, and no nonzero word is supported on
one block. Giving every block weight $1/2$ attains the claimed upper
bound on $T$. This works also at $b=3$, so by monotonicity it suffices
to prove the lower bound at $b=3$.

In that case $\ell=t+1+\epsilon-2z$ and $s=1-\epsilon$.
For $z=0$ any two pairs have combined dimension above three, giving
$T\ge(t+1+\epsilon)/2$. For $z=1$ the triple weighs at least one
and any two of the other $t$ blocks weigh at least one together, so
$T\ge1+t/2$. For $z=2$ each nonsingleton alone qualifies, giving
$T\ge t-1+\epsilon$; feasibility requires $t\ge3-\epsilon$.
For $z=3$ all blocks qualify individually, giving $T\ge t-1$ with
$t\ge5-\epsilon$. All four bounds suffice.

\paragraph{Excess four, $d\ge5$: excluding higher ranks.}
A rank-four block uses the entire surcharge, leaving $h=0$, $t-2$
pairs and $\epsilon$ singletons. Thus $T\ge t-1+\epsilon$.
Otherwise $\ell=t+2-2z$ and $s=\epsilon$. Suppose first that $z>0$.
\begin{itemize}
\item If $z=1$ and $\epsilon=0$, any two of the $t+1$ blocks have
combined dimension above three. If $\epsilon=1$, apply the two-block
bound to the $t$ pairs, then count the triple and singleton together.
Thus $T\ge(t+1+\epsilon)/2$.
\item If $z=2$, the triples weigh at least one each. The other
$t-2+\epsilon$ blocks contribute at least $(t-2+\epsilon)/2$ if there
are at least two of them. Otherwise $T\ge2$ suffices.
\item If $z=3$, the $t-1$ nonsingletons qualify individually and
$t\ge4$. If $z=4$, all $t-2+\epsilon$ blocks qualify individually
and $t\ge6$.
\end{itemize}
In each feasible case the lower bound strictly exceeds the table entry.

\paragraph{Packing the four-dimensional check space.}
It remains to consider $m=t+2+\epsilon$ blocks with $h=4$ and
$z=0$. Any three blocks have dimension at least five, so their
weights sum to at least one. For $d=5,6$ there are exactly five blocks,
and averaging over triples gives $T\ge5/3$.

Suppose $m\ge6$ and sort $y_1\le\cdots\le y_m$. Averaging the
three-block constraints on the first four blocks gives
$y_1+\cdots+y_4\ge4/3$. Among the first six blocks, either one check
map fails to be injective, or two check images intersect away from
zero. Otherwise the six images would use at least $5\cdot3+1=16$
nonzero vectors in $\F_2^4$, which has only fifteen. By~\eqref{eq:support},
one of these six blocks weighs at least one or two weigh at least one
together. In either case $y_5+y_6\ge1$, hence $y_6\ge1/2$. It follows that
\[
 T\ge \frac43+1+\frac{m-6}{2}=\frac m2-\frac23.
\]
Equality forces all four triple constraints on the first four blocks
to be tight, so $y_1=\cdots=y_4=1/3$. In particular every block weighs
at least $1/3$. For $m=5$, equality at $5/3$ likewise forces all weights
to be $1/3$, by tightness of every triple constraint.

\paragraph{Attaining the packing bound.}
Use the standard spread construction~\cite[Section 3]{BMP}. Identify the check space with $\F_4^2$. Its five one-dimensional
$\F_4$-subspaces are binary planes intersecting pairwise only in zero.
For $m=5$ assign one block of weight $1/3$ to each plane. For $m\ge6$
assign $m-4$ pairs of weight $1/2$ to one plane and each of the other
four blocks, of weight $1/3$, to a different remaining plane.
Map each pair onto its plane by a binary isomorphism and any singleton
injectively into its assigned plane. The sum of the maps is onto since
two different planes already occur as images of pairs. Its kernel
has dimension $2(t+2)+\epsilon-4=d$. No nonzero word is supported on
one block. A word supported on exactly two blocks must use two pairs
on the same plane and hence has weight one. Every larger support has
weight at least one.
\end{proof}

\begin{corollary}[When mixing ranks is necessary]\label{bin:mix}
Among the entries of Theorem~\ref{bin:table}, every detection-optimal
law assigns positive mass to tests of more than one rank precisely in
the following cases:
\[
 \begin{array}{ll}
 d\text{ odd},\ d\ge3: & b=0;\\
 d\text{ odd},\ d\ge5: & b\in\{1,2,4\}.
 \end{array}
\]
For odd $d\ge7$ and $b\in\{2,4\}$, the ranks in the support of every
detection-optimal law are exactly one and two. The respective limiting
success probabilities are
\[
 U_K=\frac{t+2}{2t+2}\quad(b=2),\qquad
 U_K=\frac{3t+5}{6t+4}\quad(b=4).
\]
\end{corollary}
\begin{proof}
Take odd $d\ge3$. At $b=0$ the ungrouped code already has $h=0$ and
no blocks above rank two. Each block weighs at least one, so the
minimum $t+1$ requires $t$ pairs and one singleton. For $b=1$ and
$d\ge5$, a triple is necessary since $z=0$ costs at least $t+1$.
Its surcharge forces $h=0$, so every ungrouped block must weigh at
least one. Attaining $t$ now requires $t-1$ pairs besides the triple.

At $b=2$, $d\ge5$, singletons alone would cost weight at least
$(2t+3)/3>(t+2)/2$ by averaging the three-block deletion bounds
on the padded list before grouping. With pairs alone, injectivity and
the budget force exactly $t+1$ pairs. Deleting one leaves dimension
below $d$, so their total weight is at least $t+1$. Triples alone
cannot supply dimension $d$, since
$3\lfloor(2t+3)/4\rfloor<2t+1$ for $t\ge2$. For $t\ge3$ even one
triple is suboptimal: in~\eqref{bin:counts}, $z=1$ forces weight at
least $t$ on nonsingletons, and $z=2$ forces weight at least $t$ on
all blocks. Both exceed $(t+2)/2$. At $d=5$ the direct sum of a pair
and a triple also attains the optimum.

At $b=4$, $d\ge5$, higher ranks have already been excluded strictly.
The number of singletons after padding but before grouping is odd.
Any one can be left unpaired, and equality in the packing argument
forces that block to weigh at least $1/3$. Thus no dummy occurs.
Singletons alone would weigh at least $(2t+5)/3$, strictly above the
optimum, so rank two is necessary as well.

For the converse, the constructions above use a single rank in all
remaining cases except possibly $b=3$ for odd $d\ge5$. There take
$t+2$ pairs of weight $1/2$, mapping each injectively into $\F_2^3$
with at least two different image planes. Their sum is onto, so the
kernel has dimension $2(t+2)-3=d$. Its minimum weighted support is
at least one. The projection of the kernel onto each pair is onto:
choose two distinct planes, each used at least twice, so deleting any
one block leaves the other images spanning the check space.
\end{proof}

\newpage
\subsection{The probability law at four excess units}
At $b=4$ and $d\ge9$, equality in the packing bound determines the multiset of probabilities as well as the ranks.

\begin{addition}[Rigidity at binary excess four]\label{thm:law}
Let $p=2$, $d\ge9$, $\lfloor K/2\rfloor=d+4$, and put
$m=\lceil(d+4)/2\rceil$. Merge repeated kernels and discard zero masses.
Every detection-optimal law has exactly $d\bmod2$ tests of rank one
and $\lfloor(d+4)/2\rfloor$ of rank two. The probability multiset is
\[
 \underbrace{\frac{2}{3m-4},\ldots,\frac{2}{3m-4}}_{4\text{ tests}},
 \qquad
 \underbrace{\frac{3}{3m-4},\ldots,\frac{3}{3m-4}}_{m-4\text{ tests}}.
\]
Even when a single rank suffices, uniform weights on the distinct kernels in the support cannot maximize detection.
\end{addition}
\begin{proof}
Normalize by $\Delta$ as in Section~1. If the trivial quotient (kernel $V$) had positive mass, rescaling the other probabilities to sum to one would increase detection.
Pad the list and pair singletons as in Theorem~\ref{bin:table}.
The strict bounds there exclude every block of rank at least three.
Thus the check dimension is four, and there are $m\ge7$ grouped blocks.
Order their weights as $w_1\le\cdots\le w_m$. We have
\[
 \sum_{i=1}^4 w_i\ge4/3,\qquad
 w_5+w_6\ge1,\qquad w_i\ge1/2\quad(i\ge6).
\]
The total $m/2-2/3$ forces equality in the first two bounds and
$w_i=1/2$ for $i\ge7$. The four triple constraints on the first four
blocks must all be tight, giving $w_1=\cdots=w_4=1/3$.
Now $1/2\le w_6\le w_7=1/2$, so all other weights are $1/2$.

Consider a singleton before pairing, including any dummy added by padding.
At least two of the first four groups are pairs outside its group, since
at most one group is a singleton. These two pairs together with the chosen
singleton have total nominal dimension five. Applying the deletion rule
before pairing shows that the singleton weighs at least $1-2/3=1/3$.
This excludes every dummy. A pair formed by combining two singletons
would weigh at least $2/3$, also impossible. Thus the original list
already had the asserted counts, and dividing by $T=(3m-4)/6$ gives
the probabilities.
\end{proof}

For $d=9$ the two possible budgets are 26 and 27. In either case
$m=7$, $\Delta=6/17$ and $U_K=17/28$. Theorem~\ref{thm:law} fixes the
multiset of probabilities for optimal \emph{detection}, not the sampling law of every
optimal \emph{decision} procedure. For example, take an optimal detection
family and sample its seven kernels uniformly. Reject a nonzero image.
On a zero image accept with probability $1/2$ on the four tests of
original weight $2/17$ and $3/4$ on the other three. The accepted masses
are $1/14$ and $3/28$, respectively, exactly $17/28$ times the original
weights. This has the same decision law on every vector as the balanced
readout of Section~1, even though uniform sampling cannot maximize
detection on these kernels.

\section{Exact values for odd primes}
\label{odd:section}

Throughout this section $p$ is odd. Write
\[
 D=d+b=\lfloor K/p\rfloor,\qquad P_j=\frac{p^j-1}{p-1}\quad(j\ge0).
\]
Thus $P_j$ counts the one-dimensional subspaces of $\F_p^j$. We assume
$K\ge pd$ throughout. If $K\ge p^d$, the identity quotient gives $T=1$;
this covers $d=1$ throughout the stated range.

The budget in units of $p$ states gives
\begin{equation}\label{odd:budget}
 h+\sum_i e_{a_i}\le b,\qquad e_a=p^{a-1}-a.
\end{equation}
In particular $h=b$ allows only rank-one blocks. Their parity-check
columns need not be distinct, even up to proportionality. By
\eqref{eq:support}, a zero column costs weight at least one, and two
proportional nonzero columns have combined weight at least one. Call a
rank-one block \emph{light} if $y_i<1/2$. Its column is nonzero, and
the light columns have distinct projective directions.

\subsection{At most two excess units}

For integers $n\ge3$ define
\[
 H_p(n)=
 \begin{cases}
 n/3 & n\le p+1,\\
 n/2-p/6 & n>p+1.
 \end{cases}
\]

\begin{lemma}\label{odd:two-rows}
In a two-dimensional parity-check space, any $n\ge3$ rank-one blocks
have total weight at least $H_p(n)$, even in the presence of other
blocks. For a system consisting just of $n$ rank-one blocks, the bound
is attained with a check matrix of rank two.
\end{lemma}
\begin{proof}
Every triple of these blocks satisfies the rank deficiency condition
in \eqref{eq:support}. Thus any $k\ge3$ of them have total weight at
least $k/3$, by averaging over triples. This proves the bound for
$n\le p+1$.

Suppose $n>p+1$. There are at most $p+1$ light columns. If all $p+1$
directions occur among them, choose an extra column. Pair it with the
light column in its direction, or with any light column if it is zero.
Set this pair aside: it contributes at least one and leaves exactly $p$
light columns. Whenever the number $k$ of remaining light columns is
between three and $p$, averaging over their triples and counting all
other columns at $1/2$ each, including any pair set aside, gives
\[
 \sum_i y_i\ \ge\ k/3+(n-k)/2\ \ge\ n/2-p/6,
\]
where the sum here is over the $n$ specified blocks. With at most one
light column the bound follows from $(n-1)/2\ge n/2-p/6$. With exactly
two, use the triple consisting of both and any third column, then count
the rest at $1/2$ each. The same bound follows.

For $n\le p+1$, use $n$ distinct directions with weights $1/3$.
For $n>p+1$, use $p$ distinct directions once each at weight $1/3$ and
$n-p$ copies of the remaining direction at weight $1/2$ each. Both
matrices span the check space. There are no zero columns, every
dependent pair costs at least one, and every set of three or more
columns costs at least one. Hence \eqref{eq:support} holds.
\end{proof}

\begin{theorem}\label{odd:small}
Suppose $d\ge2$, $pd\le K<p^d$ and $b\le2$. Put
\[
 J_p(d)=
 \begin{cases}
 d-\min\{2,\lfloor d/2\rfloor\} & p=3,\\
 d & p\ge5.
 \end{cases}
\]
The exact values are
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Excess $b$ & $0$ & $1$ & $2$ \\
\midrule
$T$ & $d$ & $(d+1)/2$ & $\min\{H_p(d+2),J_p(d)\}$ \\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
Under \eqref{odd:budget} the only possible rank above one is two at
$p=3$, with surcharge one. At $h=0$ every block must have weight at
least one. Using $c$ rank-two blocks leaves $d-2c$ rank-one blocks, so
the total is at least $d-c$, attained by complementary coordinate
blocks. Here $c=0$ for $p\ge5$, and $c\le\min\{b,\lfloor d/2\rfloor\}$
for $p=3$. This proves the $b=0$ entry, gives at least $(d+1)/2$ for
$b=1$ (the case $p=3,d=2,b=1$ admits the identity), and gives exactly
$J_p(d)$ at $b=2$ when restricted to $h=0$.

At $h=1$, each rank-two block costs weight at least one by itself,
and any pair of rank-one blocks costs at least one. There are at least
two rank-one blocks: at most one rank-two block fits, and that only
when $p=3,b=2$, for which $d\ge3$ in the stated range. Averaging over
pairs gives total weight at least $(d+1)/2$. A single parity check
with $d+1$ nonzero columns and weights $1/2$ attains it.

Finally $h=2$ requires $b=2$ and allows only rank-one blocks.
Lemma~\ref{odd:two-rows} gives exactly $H_p(d+2)$. This is at most
$(d+1)/2$, completing the comparison.
\end{proof}

\subsection{Weight deficits in the parity-check space}

A light column at a projective point $Q$ saves $z_Q=1/2-y_i$ compared
with weight $1/2$. Set $z_Q=0$ at every other point and write
$Z=\sum_Q z_Q$. Thus if $n$ blocks have rank one, their total weight
is at least $n/2-Z$. When $h=0$ put $Z=0$. A direction with $z_Q=0$
will be called missing from the light set; it may still occur among
the columns.

\begin{lemma}\label{odd:deficit}
Suppose $h\ge3$. Then $Z\le P_h/6$. If some direction is missing from
the light set, then $Z\le(P_h-1)/6$.
\end{lemma}
\begin{proof}
By \eqref{eq:support}, three collinear light points have combined
deficit at most $1/2$, and four coplanar light points have combined
deficit at most one. Indeed the corresponding triples and quadruples
of columns are dependent.

For $p\ge5$, each projective line has total deficit at most
$(p+1)/6$. If it contains at least three light points, average over
triples of them. Otherwise its total is at most $1\le(p+1)/6$.
Averaging over lines gives $Z\le P_h/6$. If a direction is missing,
average instead over lines avoiding it. Such lines exist since
$h\ge3$, and every other point occurs equally often, by the
transitivity of the stabilizer of the missing point. This gives
$Z\le(P_h-1)/6$.

For $p=3$, consider a projective plane. It has thirteen points and
four points on each line. If every pair of light points has deficit
sum at most $2/3$, then every line contributes at most $2/3$, by the
pair bound for at most two light points and triple averaging otherwise.
Thus the plane contributes at most $13/6$. If some light pair has
sum $s>2/3$, neither other point on its line can be light. At most
nine further light points remain in the plane. Any two of them have
sum at most $1-s$ by the four-point inequality. When at least two
remain, averaging over these pairs bounds the total by
\[
 s+\frac92(1-s)\le\frac{13}{6}.
\]
With at most one further light point the total is at most $3/2$.
Averaging over planes gives $Z\le P_h/6$, and for $h\ge4$ averaging
over planes avoiding a missing direction gives $Z\le(P_h-1)/6$.

It remains to handle a missing direction in the ternary plane itself.
If every light pair on a line avoiding that direction has sum at most
$2/3$, average over those lines to get $Z\le12/6$. Otherwise a pair
with sum $s>2/3$ on such a line excludes two points in addition to the
missing direction. Now at most eight further light points remain, so
the same pair argument gives $Z\le s+4(1-s)\le2$ when at least two
remain, and $Z\le3/2$ otherwise.
\end{proof}

\subsection{A range with growing excess}

\begin{theorem}\label{odd:growing}
Let $b\ge3$. Suppose either $p\ge5$ and $D\ge3(P_{b-1}+1)$, or
$p=3$ and $D\ge P_b$. Then
\begin{equation}\label{odd:formula}
 T=\begin{cases}
 D/3 & D\le P_b,\\[2pt]
 D/2-(P_b-1)/6 & D>P_b.
 \end{cases}
\end{equation}
In both cases rank-one quotients suffice.
\end{theorem}

\begin{proof}
\emph{Construction.}
Use $D$ rank-one blocks with a parity-check matrix of rank $b$.
If $D\le P_b$, choose $D$ distinct projective directions spanning
$\F_p^b$ and take one nonzero column in each, with weight $1/3$.
This is possible since $D=d+b\ge b$. If $D>P_b$, take one nonzero
column in each direction but one, and $D-P_b+1$ copies of a nonzero
column in that remaining direction. Give the single columns weight
$1/3$ each and the copies weight $1/2$ each. Deleting any one column
leaves at least $\min\{D,P_b\}-1>P_{b-1}$ distinct directions, so the
remaining columns still span. Thus every coordinate projection of the
kernel has rank one. In either case the kernel has dimension $d$, the
nominal cost is $pD\le K$, and
\eqref{eq:support} holds: there are no zero columns, each dependent
pair costs one and each set of at least three columns costs at least
one. The total weight is the right side of \eqref{odd:formula}.

\emph{Full check dimension $h=b$.}
All $D$ blocks have rank one by \eqref{odd:budget}. If $D=P_b$,
Lemma~\ref{odd:deficit} gives total weight at least
$D/2-P_b/6=D/3$. If $D>P_b$ and a direction is missing from the light
set, the stronger bound gives $D/2-(P_b-1)/6$. If all directions have
a light column, pair an extra column with the light column in its
direction, or with any light column if the extra column is zero. The
pair costs at least one. Its removal leaves a missing light direction,
and every constraint on the remaining columns is still valid. Applying
the stronger deficit bound to the remaining columns and adding one
gives the same conclusion.

For $D<P_b$ we have $p\ge5$ and $D\ge3(P_{b-1}+1)$. If all weights
are at least $1/3$, their sum is at least $D/3$. Otherwise write the least
weight as $1/3-\delta$ with $0<\delta\le1/3$. Let $Q$ be its direction,
and let $k$ be the total number of light columns. Group the other
light columns by the $P_{b-1}$ projective lines through $Q$; these
lines correspond to directions modulo $Q$. On a line with at least
two other light columns, every pair of those columns has weight sum
at least $2/3+\delta$, by the triple inequality with $Q$. Their
average weight is at least $1/3+\delta/2$. Let $s$ be the number of
lines containing just one other light column. Counting each of those
$s$ columns and the column at $Q$ at the minimum weight, and counting
the $D-k$ nonlight columns at $1/2$, gives
\[
 \sum_i y_i-D/3\ \ge\ (D-k)/6+\delta(k-3s-3)/2\ \ge\ 0.
\]
Indeed, if the coefficient of $\delta$ is negative, use
$\delta\le1/3$ and $D\ge3(s+1)$.

\emph{Smaller check dimension $h<b$.}
Set $t=b-h$. The total nominal rank is $D-t$, and the surcharge is at
most $t$. For $a\ge2$ one has
\[
 e_a\ge (p-2)a/2,
\]
since this is equivalent to $p^{a-2}\ge a/2$. Hence blocks above rank
one account for at most $2t/(p-2)$ units of rank. Counting only the
rank-one contribution gives
\begin{equation}\label{odd:smaller}
 \sum_i y_i\ge \frac D2-\frac t2-\frac{t}{p-2}-Z.
\end{equation}

For $p\ge5$ we have $Z\le P_{b-1}/6$. For $h\ge3$ this follows from
Lemma~\ref{odd:deficit}; for $h=2$ its single-line argument gives
$Z\le(p+1)/6$; for $h\le1$ use $Z\le1/2$. Equation~\eqref{odd:smaller}
therefore gives
\[
 \sum_i y_i\ge D/2-(5b+P_{b-1})/6.
\]
This proves both cases of \eqref{odd:formula}, since
\[
 5b+P_{b-1}\le 3(P_{b-1}+1),\qquad
 5b+P_{b-1}\le P_b-1.
\]
Indeed these reduce to $5b\le2P_{b-1}+3$ and $5b\le p^{b-1}-1$.
Both hold at $b=3$ and both right sides increase by at least five per
step.

For $p=3$, the required lower bound is at most $D/2-(P_b-1)/6$,
including when $D=P_b$. By \eqref{odd:smaller} it suffices to show
$9t+6Z\le P_b-1$. For $b\ge5$, Lemma~\ref{odd:deficit} gives
$6Z\le P_{b-1}$ when $h\ge3$; for $h\le2$, the trivial bound
$6Z\le3P_h\le P_{b-1}$ suffices. Now
$P_b-1-P_{b-1}=3^{b-1}-1\ge9b$ for $b\ge5$. For $b=4$ and
$h=0,1,2,3$, respectively, the bounds on $6Z$ are $0,3,12,13$,
using the lemma only in the last case. Adding $9(4-h)$ gives at most
$39=P_4-1$ in every case.

Finally, for $p=3,b=3$ we have $D\ge13$, so $d\ge10$. It suffices to
prove $\sum_i y_i\ge(d-1)/2$ when $h<3$. Only ranks one and two fit
in the budget. At $h=0$ there are at least $d-3$ blocks, each of weight
at least one. At $h=1$ there are at most two rank-two blocks, each of
weight at least one. The remaining rank-one blocks number at least
$d-3$, and their pair inequalities give total weight over all blocks
at least $(d+1)/2$. At $h=2$ at most one rank-two block fits, leaving
at least $d$ rank-one blocks. Apply Lemma~\ref{odd:two-rows} to any
$d$ of those blocks to obtain $H_3(d)=(d-1)/2$.
\end{proof}

For each fixed odd prime $p$ and excess $b$, Theorems~\ref{odd:small}
and~\ref{odd:growing} give an explicit formula for all sufficiently large
$d$. Theorem~\ref{odd:growing} also allows $b$ to grow with $d$ subject
to its lower bounds on $D$.

\section{Weighted packings in the projective plane}
\label{plane:section}

Let $d=3$ and put $B=\lfloor K/p\rfloor$. For $B=0$ the only affordable
quotient is trivial, so $U_K=1/2$. For $B\ge p^2$ the identity quotient
gives $U_K=1$. We consider the remaining range $1\le B<p^2$.
In $\PG(2,p)$ the kernel of a rank-one quotient is a projective line
and that of a rank-two quotient is a projective point. Their respective
costs in units of $p$ states are $1$ and $p$. Transferring all mass from
the trivial quotient to any nontrivial quotient already in the support
cannot increase any collision probability. A law supported on the
trivial quotient alone can be replaced by a single rank-one test.

We now normalize by collision rather than detection. Every affordable
kernel contains a nonzero vector, so $\rho_*>0$. Write
\begin{equation}\label{plane:normalization}
 F=1/\rho_*,\qquad U_K=\frac{F}{F+1},\qquad
 T=\frac{F}{F-1}\quad\text{when }F>1.
\end{equation}
At $F=1$ the detection probability is zero. The number $F$ is the maximum
total nonnegative mass on lines and points of total cost at most $B$,
subject to a capacity of one at each projective point. The load at a
point is its own mass plus the masses of all incident lines. Indeed,
nonzero vectors representing the same point have identical collision
constraints. Dividing a probability distribution by its maximum collision
produces a feasible packing, and normalizing a packing of mass $M>0$
gives maximum collision at most $1/M$.

\subsection{Eliminating the point variables}

For a set $\mathcal L$ of lines, let $E(\mathcal L)$ count the points
on none of its lines, and set
\[
 f(\mathcal L)=\max\left\{\sum_{\ell\in\mathcal L}x_\ell:
 x_\ell\ge0,\quad
 \sum_{\ell\in\mathcal L:\,Q\in\ell}x_\ell\le1
 \text{ for every point }Q\right\}.
\]
In particular $f(\varnothing)=0$.

\begin{proposition}\label{plane:eliminate}
The value with both quotient ranks allowed is
\begin{equation}\label{plane:formula}
 F=\max_{|\mathcal L|\le B}\left[
 f(\mathcal L)+\min\left\{E(\mathcal L),
 \left\lfloor\frac{B-|\mathcal L|}{p}\right\rfloor\right\}\right].
\end{equation}
\end{proposition}
\begin{proof}
Fix line masses $x_\ell$ and a set $P$ of chosen points. Filling the point
masses to their residual capacities gives total mass
\[
 |P|+\sum_{\ell\in\mathcal L}(1-|P\cap\ell|)x_\ell.
\]
Deleting all lines meeting $P$ and refilling the point masses cannot
lower this expression or increase the cost. Each chosen point now has
unit mass and lies outside the remaining lines. This proves the upper
bound in \eqref{plane:formula}. Conversely, take an optimal packing of
$\mathcal L$ and add unit masses at as many distinct external points as
the displayed minimum permits.
\end{proof}

\subsection{A plateau for odd primes}

Two lines meet, so each pair of line masses has sum at most one. By
summing over pairs, any $m\ge2$ lines have total mass at most $m/2$;
a single line has mass at most one. In the dual plane we have point
masses with total mass at most one on every line. We call a set of
points with no three collinear an \emph{arc}.

There are $p+1$ lines with no three concurrent: take the kernels of
\[
 (u,v,w)\longmapsto u+vt+wt^2\quad(t\in\F_p),\qquad
 (u,v,w)\longmapsto w.
\]
A nonzero polynomial of degree at most two has at most two roots even
when infinity counts as a root for $w=0$. These lines therefore admit
mass $1/2$ each, and their dual points form an arc of size $p+1$.

For unweighted sets of $p+2$ points, Ball and Csajb\'ok~\cite{BallCsajbok20}
give an asymptotically stronger lower bound on the number of odd secants
than the elementary estimate below. We use the estimate to bound the
total mass of a nonuniform packing, allowing more than $p+2$ points.

\begin{lemma}\label{plane:weighted}
Let $p$ be odd and $k\ge0$ an integer with $10k+2<p$. On any $p+2+k$
points of $\PG(2,p)$, nonnegative masses with sum at most one on each
line have total mass at most $(p+1)/2$.
\end{lemma}
\begin{proof}
First consider any set $X$ of $p+2$ points. Each point outside $X$ lies
on a line meeting $X$ in an odd number of points: the lines through it
partition $X$, whose size is odd. There are $p^2-1$ outside points,
and each such line contains at most $p$ of them. Hence at least $p$
lines meet $X$ in an odd number of points. If $n_i$ counts lines
meeting $X$ in $i$ points,
counting ordered pairs of distinct points and then incidences gives
\[
 \sum_i i(i-2)n_i=|X|(|X|-1)-(p+1)|X|=0.
\]
Thus $X$ contains a collinear triple, since otherwise $n_1=0$.
In particular any arc has size at most $p+1$. If no line contains more
than four points of $X$, the same identity gives
\begin{equation}\label{plane:oddlines}
 p\le n_1+n_3=4n_3+8n_4.
\end{equation}
For $k=0$, a collinear triple carries at most one and the $p-1\ge2$
remaining points carry at most $(p-1)/2$ by the pair bound.

Suppose now $k\ge1$ and a set $S$ of $p+2+k$ points has masses $x_Q$
with sum greater than $(p+1)/2$. The points of mass greater than $1/3$
form an arc $A$. There must be at least two: otherwise the total is at
most $1+(p+1+k)/3\le(p+1)/2$. Write
\[
 |A|=p+1-s,\qquad C=S\setminus A,\qquad |C|=k+1+s,
 \qquad D=\sum_{Q\in A}(1/2-x_Q).
\]
The pair bound gives $D\ge0$, although individual summands may be
negative. Our assumption gives
\begin{equation}\label{plane:deficit}
 D+s/2<\sum_{Q\in C}x_Q\le(k+1+s)/3.
\end{equation}
Thus $0\le s\le 2k+1$. Write $s=2j+\varepsilon$ with
$\varepsilon\in\{0,1\}$ and set $t=k-j+1\ge1$.

Call a line meeting $A$ twice a secant. If $Q\in C$ lies on at least
$t$ secants, choose $t$ of them. They give disjoint pairs in $A$;
for each pair the two summands in $D$ add to at least $x_Q$. The
remaining $|A|-2t=p-2k-1-\varepsilon\ge2$ points have nonnegative
combined deficit by the pair bound. Consequently $t x_Q\le D$.
There cannot be $t$ such points $Q$: their mass would be at most $D$
in total and the rest of $C$ would carry at most
$(|C|-t)/3=(3j+\varepsilon)/3\le s/2$, contrary to
\eqref{plane:deficit}. We can therefore choose $W\subseteq C$ with
\[
 w=|W|=|C|-t+1=3j+\varepsilon+1
\]
such that each point of $W$ lies on at most $k-j$ secants.

If $j=0$, the set $X=A\cup W$ has $p+2$ points and $|W|\le2$. No line
contains more than four points of $X$. Each line containing three points
of $X$ is a secant through one point of $W$, except possibly the line
through two points of $W$. Each line containing four contributes two
secant incidences with $W$. Hence $n_3+2n_4\le2k+1$, contradicting
\eqref{plane:oddlines} since $8k+4\le10k+2<p$.

Finally suppose $j\ge1$. For each $a\in A$, distribute the other
$p+1+j$ points of $A\cup W$ among the $p+1$ lines through $a$.
The total number beyond the first on each occupied line is at least
$j$. On a secant this excess equals the number of points of $W$ on the
line. On a line with no second point of $A$ it is at most the number
of unordered pairs of points of $W$ on that line. Each such pair is
counted for at most one $a$, since its line contains just one point
of $A$. Summing and using $w\le3j+2\le5j$ gives
\[
 j(p-2j)\le j|A|\le 2w(k-j)+\binom{w}{2}
 \le 5j\left(2k-\frac j2+\frac12\right).
\]
It follows that $p\le10k-j/2+5/2\le10k+2$, again a contradiction.
\end{proof}

\begin{theorem}[Odd-prime plateau]\label{plane:plateau}
Let $p$ be odd and $k=\lfloor(p-3)/10\rfloor$. Then
\[
 U_K=\begin{cases}
 p/(p+2) & B=p,\\[2pt]
 (p+1)/(p+3) & p+1\le B\le p+2+k.
 \end{cases}
\]
For $p\ge5$ no optimum in this range uses a rank-two quotient.
\end{theorem}
\begin{proof}
At $B=p$ the pair bound limits the line mass to $p/2$, while a point
alone gives at most one. At the larger budgets the line mass is at
most $(p+1)/2$ by Lemma~\ref{plane:weighted}: enlarge the dual support
to $p+2+k$ distinct points by adding zero masses. Both line bounds are
attained by giving mass $1/2$ to $p$ or $p+1$ of the evaluation lines,
respectively.

Since $p+2+k<2p$, a packing containing a point can use at most one
point and at most $2+k$ lines. Its mass is at most $1+(2+k)/2$, by the
pair bound when there are at least two lines and the single-line bound
otherwise. This is at most $(p+1)/2$, strictly so for $p\ge5$.
Now apply \eqref{plane:normalization}.
\end{proof}

\subsection{When both quotient ranks are necessary}

After duality the line masses become point weights, and the counting
argument for the pencil identity in~\cite[Lemma 2.13]{YAS19} applies to
real weights. The resulting weighted arc bound also follows from a
second moment calculation. Let $m$ distinct lines have masses $x_\ell$
of sum $M$, and let $d_Q$ be their combined load at $Q$. Two distinct
lines meet once, and each line contains $p+1$ points. Thus
\[
 M^2+p\sum_\ell x_\ell^2=\sum_Q d_Q^2
 \le\sum_Q d_Q=(p+1)M.
\]
By Cauchy--Schwarz this implies
\begin{equation}\label{plane:moment}
 M\le\frac{m(p+1)}{m+p},
\end{equation}
including the case $m=0$. In particular, when $B<p^2$ a packing using
only lines has mass strictly less than $p$. One using only points has
mass at most $\lfloor B/p\rfloor\le p-1$.

A useful refinement retains the integrality of incidences. For every
integer $0\le k\le p$,
\begin{equation}\label{plane:pencil}
 m+p<(p+1)(k+1)\quad\Longrightarrow\quad (m+p-k)M\le mp.
\end{equation}
Indeed, for $m>0$ choose a heaviest line of mass $x\ge M/m$.
The multiplicities at its $p+1$ points sum to $m+p$, so some point
has multiplicity at most $k$ and load at most $kx$. Adding all loads
along this line gives $M+px\le p+kx$, proving the estimate.
The case $m=0$ is immediate.

\begin{proposition}\label{plane:forced}
For odd $p$ every optimum uses both ranks if
\[
 \frac{p^2+p+2}{2}\le B<p^2.
\]
For $p\ge5$ this also holds at $B_*=p(p+1)/2$.
\end{proposition}
\begin{proof}
The $p+1$ evaluation lines cover $(p+1)^2-\binom{p+1}{2}$ points
because no three are concurrent. This leaves $p(p-1)/2$ of the
$p^2+p+1$ points uncovered. Give each line mass $1/2$ and each of
$(p-1)/2$ distinct uncovered points mass one. The cost is
$p+1+p(p-1)/2=(p^2+p+2)/2$ and the mass is $p$, strictly better
than either rank alone.

For the extra endpoint write $p=2t+1$, $t\ge2$. Remove just one
evaluation line, retaining the same $t$ points. This costs $B_*$ and
gives $p-1/2$, whereas points alone give at most $t+1$. For $m\le B_*$
the pencil bound~\eqref{plane:pencil} with $k=t+1$ gives
$(m+t)M\le mp$. If $M\ge p-1/2$, this would imply
$m\ge 2t(p-1/2)>p(t+1)=B_*$, a contradiction.
\end{proof}

\begin{addition}[An earlier interval of forced mixing]\label{thm:interval}
For every prime $p\ge5$ and $d=3$, both ranks are necessary in
every optimum whenever
\[
 B_0=\frac{p^2-p+2}{2}\ \le B\le\
 m_0=\frac{p^2-1}{2}.
\]
\end{addition}
\begin{proof}
Use the $p+1$ evaluation lines at mass $1/2$ and $(p-3)/2$ uncovered
points at mass one. This costs $B_0$ and gives mass $p-1$.
Points alone give at most $\lfloor m_0/p\rfloor<p-1$.

Dualize a line-only packing of positive mass $M$ to at most $m_0$
weighted points. A heaviest point has mass $x\ge M/m_0$. Put
$s=(p-1)/2$. Some line through this point contains at most $s$ points
of the support, including the point itself, since
$(m_0-1)/(p+1)<s$. Its load is at most $sx$. Summing the $p+1$ loads
through the heaviest point gives
\[
 M+px\le p+sx,\qquad
 M\le p-\frac{p+1}{2}x\le p-\frac M{p-1}.
\]
Hence $M\le p-1$. Equality forces exactly $m_0$ supported points,
all of mass $2/(p+1)$. At every supported point, equality in the pencil
bound now forces one line meeting the support in $s$ points and $p$
lines meeting it in $s+1$ points. Counting incidences gives
$m_0/s=p+1$ lines of the first kind and $pm_0/(s+1)=p(p-1)$ of
the second. The remaining $p$ lines avoid the support.
Their union contains at least $p(p+1)-\binom p2$ points by counting
pair intersections. This exceeds the available $p^2+p+1-m_0$ points
by $(p-3)/2$, a contradiction.
\end{proof}

For a prime plane, Ball's multiple blocking set bound~\cite[Theorem 4.2(ii)]{Ball96}
also rules out the uniform support obtained in the equality case.
Its complement meets each line in at least $t=(p+1)/2$ points and
would therefore have size at least $(t+1)p$, again too large by
$(p-3)/2$. The weight argument reduces the problem to this uniform
case. Once the arc is constructed, the direct proof uses only the
incidence axioms.

\begin{addition}[A terminal interval from translated parabolas]\label{thm:terminal}
For every prime $p\ge23$ in dimension three, every optimum uses both
ranks throughout
\[
 p(p-1)/2\le B<p^2.
\]
More precisely, put $t=(p-1)/2$. For $p\ge29$ let $r$ be the size of
the set in Table~\ref{tab:offsets} if $p<129$, and
otherwise let $r$ be the least integer with $p(33/64)^r<1$.
The lower endpoint may be replaced by
\[
 p(t-s),\qquad s=\left\lfloor\frac{p}{2r-2}-r-\frac12\right\rfloor.
\]
In particular the saving $ps$ over the stated endpoint is asymptotic
to $\tfrac12\log(64/33)\,p^2/\log p$.
\end{addition}

\begin{proof}
We first give a criterion for a terminal interval. Suppose $n$ points
in the dual plane meet each line in at most $h\ge1$ points and avoid
at least $a$ lines. The corresponding primal packing has mass $n/h+a$
and costs $n+pa$: give each primal line mass $1/h$ and use $a$ external
points at mass one. If $n/h+a\ge p$, neither pure rank can match this
mass at any budget below $p^2$, by~\eqref{plane:moment}. In particular,
a single certificate settles \emph{every} budget from $n+pa$ to $p^2-1$.

In the affine part of the dual plane use the translates
\[
 \{(x,x^2+c):x\in\F_p,\ c\in C\},\qquad |C|=r.
\]
Write $N$ for the nonzero nonsquares. We choose $C\subseteq-N$ so that
\begin{equation}\label{plane:translate}
 \text{for each }z\in\F_p\text{ there is a }c\in C
 \text{ with }z-c\in N.
\end{equation}
The line $y=ux+v$ meets these translates at the roots of
$(x-u/2)^2=z-c$ with $z=v+u^2/4$. It therefore contains at most $2r-2$
points. For $z=0$ it contains none, giving $p$ external lines, one
per slope. Vertical lines meet the set in $r\le 2r-2$ points, and
the line at infinity misses it.

\begin{table}[ht]
\caption{Offsets for the small primes. Each row entry $C$ satisfies
$-C\subseteq N$ and $C+N=\F_p$, checked by listing the nonsquares.}
\label{tab:offsets}
\centering\small
\begin{tabular}{@{}rl@{\qquad}rl@{\qquad}rl@{}}
\toprule
$p$&$C$&$p$&$C$&$p$&$C$\\
\midrule
23&1,2,3,6 & 59&1,3,4,5,12 & 97&5,7,10,13,30\\
29&2,3,10,11 & 61&2,6,40,44 & 101&2,3,7,10,34\\
31&1,2,4,25 & 67&1,4,6,14,56 & 103&1,2,4,7,8\\
37&2,5,6,24 & 71&1,2,3,4,8 & 107&1,3,4,12,48\\
41&3,6,11,14 & 73&5,7,10,14,28 & 109&2,6,8,18,50\\
43&1,4,11,40 & 79&1,2,4,5,32 & 113&3,5,6,19,94\\
47&1,2,16,21 & 83&1,3,4,7,10 & 127&1,2,4,8,32\\
53&2,5,27,30 & 89&3,6,7,14,75 &&\\
\bottomrule
\end{tabular}
\end{table}

For $p\ge129$ we have $r\le u=\lfloor\sqrt{p/2}\rfloor$. Indeed,
$p(33/64)^u<2(u+1)^2(33/64)^u<1$ since the latter expression
is less than one at $u=8$ and decreases thereafter.
Choose $r$ distinct offsets uniformly from $-N$.
For $z\ne0$, at least $(p-5)/4$ of the $t$ possible offsets satisfy
$z-c\in N$. Indeed, with $\chi$ the quadratic character extended by
zero,
\[
 4|N\cap(N-z)|=p-3+\chi(z)+\chi(-z).
\]
Expand $(1-\chi(x))(1-\chi(x+z))$ away from $0,-z$ and use
$\sum_x\chi(x(x+z))=-1$: for $x\ne0$ the substitution $1+z/x$
visits every field element except one. Sampling without replacement,
the probability that some $z$ fails~\eqref{plane:translate} is at most
\[
 p\left(\frac{p+3}{2(p-1)}\right)^r
 \le p(33/64)^r<1.
\]
This proves existence. The smaller cases are given in Table~\ref{tab:offsets}.

For $p\ge29$ the displayed $s$ is nonnegative, by the table or
$p\ge2r^2$ in the probabilistic range. Use $n=pr$, $h=2r-2$ and
$a=t-r-s$ (between zero and $p$). The mass is
\[
 \frac{pr}{2r-2}+t-r-s
 =p+\left(\frac{p}{2r-2}-r-\frac12-s\right)\ge p.
\]
The asymptotic saving follows from
$r=\log p/\log(64/33)+O(1)$.
For $p=23$ take $r=4$ and $a=7$, obtaining mass $67/3$ at cost $253$.
Through $B=276$ the pencil estimate~\eqref{plane:pencil} with $k=12$
bounds the pure line mass by $276\cdot23/287<67/3$; pure points give
at most twelve. For $B\ge277$ apply Proposition~\ref{plane:forced}.
\end{proof}

The theorem gives a uniform finite range, with an explicit family of
witnesses. The sampling argument below gives a lower starting budget
asymptotically. Neither argument requires the optimal support to vary
monotonically with the budget.

\begin{addition}[The order-five transition is not monotone]\label{thm:five}
For $p=5$ and $d=3$, every detection-optimal law uses both ranks
one and two precisely at
\[
 B\in\{11,12\}\cup\{14,15,\ldots,24\}.
\]
Thus the first compulsory mixture occurs at $K=55$. At $B=13$
a pure optimum exists again.
\end{addition}
\begin{proof}
Below six a mixture is unaffordable. At $6\le B\le9$ a mixture has
only one point and at most four lines, hence mass at most three by
the pair bound. Six evaluation lines attain three. At $B=10$ a
mixture has one point and at most five lines, hence mass at most $7/2$.

Here is a line-only witness of mass $7/2$, described in the dual plane.
Give four vertices of a quadrangle mass $1/2$ each. Each side contains
two vertices, one intersection of opposite sides and three points on no
other side. Thus exactly $31-(4+3+6\cdot3)=6$ points are off all
sides. Give these six mass $1/4$ each. Every side has load one.
A nonside through a vertex meets the three opposite sides in three
distinct further points, leaving at most two points off all sides.
A line missing all four vertices meets the six sides in at least three
points, since at most two sides pass through any nonvertex. These pure
witnesses dominate every mixture at the indicated budgets; they need
not be proved optimal among pure packings.

Theorem~\ref{thm:interval} forces mixing at $11,12$, and
Proposition~\ref{plane:forced} at $15\le B\le24$. At $B\ge25$
the identity quotient suffices. It remains to resolve $13$ and $14$.
In the following small certificates $abc$ denotes the line with
equation $aX+bY+cZ=0$ over $\F_5$. The listed masses satisfy the
line-packing constraints by direct substitution of the $31$ points
$1uv,0\!1v,001$.

\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
Budget & Mass per line & Lines\\
\midrule
13 & $1/5$ & $100,104,140$\\
   & $3/10$ & $010,001,102,113,120,131$\\
   & $2/5$ & $111,011,123,132$\\
\midrule
14 & $1/4$ & $100,010,001,112,121$\\
   & $1/2$ & $111,012,103,120$\\
\bottomrule
\end{tabular}
\end{center}

\emph{The return at thirteen.}
The first packing has mass four. A mixed packing with two points has
at most three lines and hence mass at most $7/2$. One point leaves
at most eight lines. We show that these carry at most three, so a pure
packing matches every mixture. A mixed packing of mass four is given
by six evaluation lines and one external point.

Dualize the lines to eight points, padding with zero weights if needed.
If four are collinear, they contribute at most one and the rest at
most two. Otherwise each point lies on a collinear triple, since its
seven partners occupy six directions. Two disjoint triples suffice:
their combined weight is at most two, and the remaining pair carries
at most one. Suppose then that any two triples intersect in the set.
If a point lies on three triples, they cover seven points. A triple
through the eighth cannot contain their common point and would have
to meet all three in its two remaining positions. Otherwise each point
is on at most two triples, so there are at most four triples (count
those meeting one fixed triple). Their union has size
$3j-\binom j2\le6$ for $j\le4$ triples, again impossible.

\emph{The switch back at fourteen.}
The second packing leaves the point $111$ free. Giving it mass one
brings the total to $17/4$. Points alone give at most two. Suppose
that lines alone could reach $M\ge17/4$. In the dual plane pad the
support to a set $S$ of fourteen points. Summing the six loads through
each $Q\in S$ gives $M+5x_Q\le6$, whence
\[
 x_Q\le7/20,\qquad
 d_Q=7/20-x_Q\ge0,\qquad
 D=\sum_{Q\in S}d_Q\le13/20.
\]
Five collinear points would require deficit at least $15/20$, so
there are none. If $n_i$ lines meet $S$ in $i$ points, counting
ordered pairs and incidences gives
$\sum_i i(i-3)n_i=14\cdot13-2\cdot14\cdot6=14$.
Thus $4n_4=14+2n_1+2n_2$, in particular $n_4\ge4$.

Each four-secant requires deficit at least $8/20$. Any two must
therefore meet in $S$, at a point of deficit at least $3/20$.
If no three are concurrent, four such lines give six distinct
intersections, exceeding $D$. If three are concurrent at $Q$, then
$D+2d_Q\ge24/20$, so $d_Q\ge11/40$. A further four-secant avoiding
$Q$ would require an additional $8/20$, again impossible. Consequently
all four-secants go through $Q$.

Deleting $Q$ leaves thirteen points with at most three on any line.
Through each of them the twelve others fill all six directions in
pairs. Thus every occupied line contains three points, giving
$13\cdot6/3=26$ occupied lines and five external lines. Their union
has size at least $5\cdot6-\binom52=20$, greater than the eighteen
points available. This final contradiction rules out the pure packing.
\end{proof}

\paragraph{Independent finite calculation.}
The classification in Theorem~\ref{thm:five} uses no optimization
software. An additional calculation determines the values at the two
switches. Let $f_m$ denote the maximum of $f(\mathcal L)$ over sets of
$m$ lines. The supplementary programs give
\[
\begin{array}{c|rrrr}
 m&8&9&13&14\\ \hline
 \text{representatives tested}&42&92&669&832\\
 f_m&3&13/4&4&4
\end{array}
\]
Since zero weights are allowed, $f_m$ bounds every smaller line
support. At $B=13$ the pure and mixed witnesses are both optimal, with $F=4$.
At $B=14$ a single point leaves at most nine lines and two points
leave at most four, so $F=17/4$ by the displayed witness.

For completeness, the calculation covers every dual support as follows.
A set of at least eight points contains a projective frame. Otherwise
take a triangle: all remaining points must lie on its sides, and two
interior points of different sides together with the two vertices
opposite those sides form a frame. One side and an extra point give
at most seven. Map an ordered frame to $100,010,001,111$ by a linear
change of coordinates and diagonal rescaling. The program
\texttt{frames.cpp} scans all $\binom{27}{m-4}$ completions, skipping
only those reached from a tested representative by projective maps.
It changes frame by a transposition or by replacing a frame point by
a selected point whenever the new tuple is a frame, checking that
each transformation permutes the plane. These moves need not generate
every equivalence: additional representatives do no harm.

For each remaining incidence matrix $A$ (rows indexed by all points,
columns by the selected lines), \texttt{plane.py} uses exact simplex
pivots and checks nonnegative rational vectors $x,y$ with
$Ax\le\mathbf1$, $A^\top y\ge\mathbf1$ and
$\mathbf1^\top x=\mathbf1^\top y$. Weak duality certifies the value
on that support independently of pivot selection. No padding is used
to infer an external point: the two lower bounds use the explicit
certificates above.

\subsection{Bounds for growing budgets}

\begin{proposition}\label{plane:bounds}
Let $p$ be odd, $N=p^2+p+1$ and $L=\log(2N)$, with natural logarithm.
For any integer $1\le m\le B<p^2$, put $\mu=m(p+1)/(p(p-1))$. Then
\begin{equation}\label{plane:sandwich}
 \left\lfloor\frac{B-m}{p}\right\rfloor+
 \frac{m}{\mu+2\sqrt{\mu L}+2L}
 \le F\le \frac Bp+p+2-2\sqrt{p+1}.
\end{equation}
\end{proposition}
\begin{proof}
For a packing with $r$ lines, use \eqref{plane:moment} and put
$t=(r+p)/p$. Its mass is at most
\[
 \frac{B-r}{p}+\frac{r(p+1)}{r+p}
 =\frac Bp+p+2-t-\frac{p+1}{t}
 \le\frac Bp+p+2-2\sqrt{p+1}.
\]

For the lower bound, take an arc $D$ of $p+1$ points, dual to the
evaluation lines. There are $\binom{p+1}{2}$ secants and $p+1$
tangents, since at each arc point exactly one line meets no other
arc point. This leaves $p(p-1)/2$ lines disjoint from $D$. Each point
lies on at most $(p+1)/2$ of them: at a point outside $D$ at least
$(p+1)/2$ lines through it are needed to cover the arc.

Sample $m$ lines independently and uniformly, with replacement, from
those disjoint from $D$. The number $Z$ of occurrences through a fixed
point is binomial with mean at most $\mu$. For $0\le t\le1$,
\[
 \mathbb E\,e^{t(Z-\mu)}
 \le \exp\bigl(\mu(e^t-1-t)\bigr)\le \exp(\mu t^2),
\]
by $1+u\le e^u$ and $e^t-1-t\le(e-2)t^2$. Set
$t=\min\{1,\sqrt{L/\mu}\}$. Then $\mu t^2\le L$ and
$t(2\sqrt{\mu L}+2L)\ge2L$. Markov's inequality bounds the probability
of $Z>\mu+2\sqrt{\mu L}+2L$ by $e^{-L}$. The union bound over all
$N$ points is at most $1/2$.

Fix an outcome satisfying this load bound everywhere. Give each sampled
occurrence mass $1/(\mu+2\sqrt{\mu L}+2L)$ and combine repeated lines.
This uses at most $m$ units of budget and leaves every point of $D$
free. Add unit masses at $\lfloor(B-m)/p\rfloor\le p-1$ of these points.
\end{proof}

\begin{corollary}\label{plane:asymptotic}
As $p$ tends to infinity through odd primes, let
$m_0=\lceil p^{5/3}L^{1/3}\rceil$. Uniformly for $m_0\le B<p^2$,
\[
 F=p+B/p-O\bigl(p^{2/3}L^{1/3}\bigr).
\]
For all sufficiently large $p$, every optimum uses both ranks whenever
$4p^{5/3}L^{1/3}\le B<p^2$. More generally, if $p\log p=o(B)$ and
$B<p^2$, then $F=p+B/p+o(p)$.
\end{corollary}
\begin{proof}
Take $m=m_0$ in \eqref{plane:sandwich}. We have
$\mu\ge m/p\ge p^{2/3}L^{1/3}$ and
$m/\mu=p-2+2/(p+1)$. Using $1/(1+x)\ge1-x$ for $x\ge0$ gives
\[
 \frac{m}{\mu+2\sqrt{\mu L}+2L}
 \ge p-2-2p^{2/3}L^{1/3}-2p^{1/3}L^{2/3}.
\]
The floor term is at least $B/p-p^{2/3}L^{1/3}-1-1/p$. Adding proves
the first estimate, and the lower bound exceeds $p$ at
$B\ge4p^{5/3}L^{1/3}$ for all sufficiently large $p$. Neither rank
alone can reach $p$. Finally, if $p\log p=o(B)$ but $B<m_0$, use
$m=B$ instead. Then $L/\mu=o(1)$ and $B/p=o(p)$, so the lower bound
is $p+o(p)$. The upper bound in \eqref{plane:sandwich} completes the
proof in both ranges.
\end{proof}

\subsection{The two smallest planes}

\begin{proposition}\label{plane:small}
For $p=2$ the values of $F$ at $B=1,2,3$ are $1,1,2$, respectively.
For $p=3$ they are
\[
\begin{array}{c|cccccccc}
 B&1&2&3&4&5&6&7&8\\ \hline
 F&1&1&3/2&2&2&5/2&3&3 .
\end{array}
\]
\end{proposition}
\begin{proof}
At $B=1,2$ a single line attains one; a pair of lines or one point
cannot do better. For $p=2,B=3$ a packing with a point can use at most
one point and one line. Putting the point off the line gives mass two,
while lines alone give at most $3/2$.

For $p=3$, Theorem~\ref{plane:plateau} settles $B=3,4,5$. At $B=6$,
six lines contain a concurrent triple since a dual arc has size at most
four. The triple contributes at most one and the remaining three lines
at most $3/2$. Fewer lines alone give at most $5/2$. One point leaves
room for at most three lines, giving at most $1+3/2$, and two points
leave no room for a line. Three evaluation lines of mass $1/2$ and one
external point of mass one attain $5/2$.

At $B=7,8$ lines alone give less than three by \eqref{plane:moment}.
With one point, at most five lines remain, of mass at most two by
Lemma~\ref{plane:weighted} with $k=0$. Two points leave at most two
lines of mass at most one. Four evaluation lines and one external
point attain three.
\end{proof}

At $p=3$, both ranks are necessary already at $B=6$.
Points alone give at most two, as do at most five lines. If six lines
attained $5/2$, deleting any one would leave mass at most two.
Each line would therefore carry at least $1/2$, contradicting the total.

\section{Scope and verification}
Below $K=pd$ the decision success is $1/2$. At and above this threshold, Theorem~\ref{env:finite} gives a finite computation with $b=\lfloor K/p\rfloor-d$. Even for $d=3$, finding a short formula outside the ranges evaluated here remains open: one must optimize a nonuniform line packing together with the cost of adding external points.

\paragraph{Binary dimension seven.}
Theorem~\ref{bin:table} and Corollary~\ref{bin:mix} give the following values for $p=2$, $d=7$. The last column lists the quotient ranks in one optimal construction, with multiplicities. Each rank-$a$ test costs $2^a$ states.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Width $K$ & Excess $b$ & $T$ & $U_K$ & Ranks in a construction \\
\midrule
14, 15 & 0 & $4$   & $4/7$ & $2,2,2,1$ \\
16, 17 & 1 & $3$   & $3/5$ & $3,2,2$ \\
18, 19 & 2 & $5/2$ & $5/8$ & $2,2,2,2,1$ \\
20, 21 & 3 & $5/2$ & $5/8$ & $2,2,2,2,2$ \\
22, 23 & 4 & $7/3$ & $7/11$ & $2,2,2,2,2,1$ \\
\bottomrule
\end{tabular}
\end{center}
Widths 18 and 20 both give success $5/8$. Every detection-optimal law at width 18 uses both ranks one and two, whereas rank two alone suffices at width 20.

\paragraph{Finite checks.}
The program \texttt{check\_mixed.py} uses rational linear programming on grouped parity-check columns in 135 cases: $p\in\{2,3,5\}$, $2\le d\le16$ and $0\le b\le2$. For the two smallest projective planes it tests line sets up to symmetry, allowing point masses even on occupied lines. This tests the packing problem without assuming~\eqref{plane:formula}. The orbits cover 128 and 8192 line sets, respectively.

The program \texttt{check\_binary\_blocks.py} counts nonzero words by syndrome and verifies the minimum weighted support for 64 constructions at $1\le d\le32$, $b=3,4$. It checks deletion and packing lower bounds on 2354 padded rank profiles.

\paragraph{Formal verification.}
The original proof map gives Lean~4 counterparts for results 1--15
(with the original endpoint in Proposition~\ref{plane:forced}) and
Theorems~\ref{thm:law} and~\ref{thm:interval}. It covers both directions
of the code reduction and the coordinate plane, and includes the binary
table and rank proofs from the earlier state-budget development. For
Theorem~\ref{env:finite}, the formal proof uses classical finite enumeration
of bounded cores with at most one repeatable block. It proves existence,
not correctness of an executable solver.

The supplementary Lean module proves the pencil inequality, the added
endpoint, the general terminal criterion for an $h$-arc with external
lines, and the order-five first transition given a six-arc. The
probabilistic construction in Theorem~\ref{thm:terminal} is a paper
proof. The program \texttt{check\_parabolas.py} verifies all entries of
Table~\ref{tab:offsets} by counting roots over the prime fields.

\begin{samepage}
\section*{Use of AI tools}
OpenAI ChatGPT and Codex, including GPT-6.3 Astra agents, assisted with
developing mathematical arguments, searching the literature, programming,
formalising and reviewing the proofs in Lean, and drafting and revising the
manuscript. The author directed the work and takes responsibility for the
manuscript.
\par\end{samepage}

\newpage
\def\bibliofont{\normalfont\normalsize}

\end{document}